\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}

\newcommand{\Zp}{\mathbb Z_p}

\allowdisplaybreaks[1]
\title[Weighted binomial dilations]{Weighted binomial dilations from two Lucas sums and the $p$-adic dilogarithm}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\hypersetup{pdftitle={Weighted binomial dilations from two Lucas sums and the p-adic dilogarithm},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newcommand{\Li}{\operatorname{Li}_2}
\newcommand{\oo}{\mathcal O}
\begin{document}
\begin{abstract}
We prove quadratic and cubic dilation congruences for polynomially
weighted Lucas coefficients. The admissible degree in the rational
factor $1-N/k$ grows with the two binomial exponents. Two unweighted
sums govern all weights. For the cubic sum we apply the Coleman
dilogarithm at the roots of $X^2-X-1$. A common half-block calculation
then transfers the comparison to every allowed weight at every height.
Three specializations recover supercongruences of Z.-W. Sun for which
Lean proofs have already been reported.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Let $p$ be prime, $v_p(p)=1$, and $N$ a positive multiple of $p$.
In the three sequences of Sun \cite[No.~82, pp.~68--69]{sun},
the inner coefficient $\binom{N-k}k$ is common. The outer factor
changes both the oscillation and the exponent of the required modulus.

\subsection*{Main results}
For integers $1\le k\le N/2$ put
\[
 d(N,k)=\frac N{N-k}\binom{N-k}k,\quad
 J_e(N,k)=(-1)^{ek}(N/k)^{e-1}d(N,k),\quad e\in\{1,2\}.
\]
Use the three variables
\[
 U=1-N/k,\qquad V=(-1)^{k-1}\binom{N-1}{k-1},\qquad
 W=-\binom{N-1}{2k-1}.
\]
For $P$ a polynomial over $\Zp$, write
\[
 D_e(N;P)=\sum_{1\le 2k\le N}J_e(N,k)P(U,V,W).
\]
The sum is allowed to take values in $\mathbb Q_p$. All congruences
of rational quantities refer to their differences in that field.

\begin{introtheorem}[Polynomial weights]\label{A}
For $e=1$ let $p>3$, and for $e=2$ let $p>5$. Suppose each monomial
$U^hV^jW^l$ occurring in $P\in\Zp[U,V,W]$ satisfies
\[
 h\le j+l+2-e.
\]
Then for every positive multiple $N$ of $p$, with $r=v_p(N)$,
\[
 D_e(N;P)-D_e(N/p;P)\in p^{(e+1)r}\Zp .
\]
\end{introtheorem}
The proof ends in \hyperref[finish]{Section~\ref*{finish}}. The
degree condition controls the terms for which $v_p(k)>r$. It places
no upper bound on $j$ or $l$.

For $k\ge1$ set $B(k)=\binom{2k}k$, with $B(k/p)=0$ if $p\nmid k$,
and define
\[
 \mu_e(k)=\frac{(-1)^{(e-1)k}}{k^e}\big(B(k)-B(k/p)\big).
\]
For an odd integer $L>1$, let $I_0(L)$ and $I_1(L)$ be the sets of
positive integers strictly between $0,L/2$ and $L/2,L$, respectively.
\begin{introtheorem}[Shifted central coefficients]\label{B}
With $p,e$ as in Theorem~\ref{A}, for every $r\ge1$,
$a\ge0$ integral and $c\in\{0,1\}$,
\[
 \sum_{d\in I_c(p^r)}\mu_e(ap^r+d)\in p^r\Zp .
\]
\end{introtheorem}
The proof in \hyperref[finish]{Section~\ref*{finish}} yields
Theorem~\ref{B} before applying the induction to general weights.

\begin{introcorollary}[Sun's three sequences]\label{C}
For $N\ge1$ put
\[
 a_N=\sum_{0\le 2k\le N}(-1)^k\binom N{2k}\binom{N-k}k,\qquad
 b_N=\sum_{0\le 2k\le N}\binom Nk^2\binom{N-k}k,
\]
\[
 c_N=\sum_{0\le 2k\le N}\binom N{2k}^2\binom{N-k}k.
\]
For every integer $n\ge1$ one has
\[
 \frac{a_{pn}-a_n}{(pn)^2}\in\Zp\quad(p>3),\qquad
 \frac{b_{pn}-b_n}{(pn)^3},\quad
 \frac{c_{pn}-c_n}{(pn)^3}\in\Zp\quad(p>5).
\]
\end{introcorollary}
We give the substitutions in \hyperref[examples]{Section~\ref*{examples}}.

\subsection*{Prior work}
Sun's Remark~82 reports the denominator $p^2n$ for all three
sequences at $p>5$. The corresponding OEIS entries
\cite{oeis} also record the denominator $p^3n^2$ for the latter two.
The three statements of Corollary~\ref{C} have earlier
Lean proofs credited by Left to Solve to \texttt{@marcusbuffett}
on 28 November 2026 \cite{formalA,formalB,formalC}. The public
descriptions for the first two use respectively a coefficient
decomposition and Gaussian binomials. We do not claim priority for the
corollary. Our aim is the common weight theorem and the shifted
congruences. We use Jacobsthal's binomial congruence in the form
recorded by Osburn, Sahu and Straub \cite[Eq.~(19)]{oss}.
The separation at the midpoint is related to their grouping by
two integer parts in their Section~2. Here the two
cancellations are obtained from full sums of lengths $p^r$ and $2p^r$.

\section{Proof strategy and dependencies}
The two comparison sequences are $T_e(N)=D_e(N;1)$. The essential
analytic step concerns $T_2$ alone. The arithmetic step removes
successively all unit factors which vary on shorter intervals.
\begin{center}
\begin{tikzpicture}[every node/.style={align=center,font=\small},
box/.style={draw,rounded corners=2pt,inner sep=4pt,text width=35mm},
main/.style={box,thick,fill=gray!10},ext/.style={box,dashed,draw=citeblue},
arr/.style={-{Stealth[length=2mm]},semithick}]
\node[ext] (co) at (0,0) {Coleman calculus\\\cite{coleman,besser}};
\node[box] (lu) at (4.6,0) {Section~\ref{luc}\\Lucas identities};
\node[ext] (ja) at (9.2,0) {Jacobsthal\\\cite[Eq.~(19)]{oss}};
\node[box] (di) at (0,-1.6) {Section~\ref{dil}\\Unit series};
\node[box] (ts) at (4.6,-3.2) {Section~\ref{comparison}\\Both comparisons};
\node[box] (df) at (9.2,-1.6) {Lemma~\ref{difference}\\Dilation difference};
\node[box] (sh) at (9.2,-3.2) {Lemmas~\ref{shift}, \ref{strip}\\Shifts and weights};
\node[main] (bb) at (6.9,-4.9) {Theorem~\ref{B}\\Section~\ref{finish}};
\node[main] (aa) at (6.9,-6.4) {Theorem~\ref{A}\\Section~\ref{finish}};
\node[main] (cc) at (2.3,-6.4) {Corollary~\ref{C}\\Section~\ref{examples}};
\draw[arr] (co)--(di);\draw[arr] (lu)--(ts);\draw[arr] (di.south)|-(ts.west);
\draw[arr] (ja)--(df);\draw[arr] (df)--(sh);
\draw[arr] (ts)--(bb);\draw[arr] (sh)--(bb);
\draw[arr] (bb)--(aa);\draw[arr] (aa)--(cc);
\draw[arr] (sh.east)--++(.45,0)|-(aa.east);
\end{tikzpicture}
\end{center}
Dashed boxes indicate external tools. Thin boxes are internal
steps and heavy boxes mark the principal conclusions. Jacobsthal
is used for shifts as well as differences. The induction uses
Theorem~\ref{B} at strictly smaller exponents only.

\section{Lucas identities}\label{luc}
Let $V_j=\alpha^j+\beta^j$, where $\alpha,\beta$ are the roots of
$X^2-X-1$. The index distinguishes $V_j$ from the binomial weight $V$.
We first establish
\begin{align}
 1+T_1(N)&=\zeta_6^N+\zeta_6^{-N},\label{first}\\
 \frac{T_2(N)}N&=\sum_{1\le j<N}\frac{V_j-1}{j}
                 +\frac{2(V_N-1)}N,\label{second}
\end{align}
where $\zeta_6$ is a primitive sixth root of unity. For the first
identity, the coefficient of $u^k$ in the sum of the $N$th powers
of the roots of $X^2-X-u$ equals $d(N,k)$ for $k>0$.
Indeed, the formal series $-\log(1-t-ut^2)$ is the generating
series of these power sums divided by $N$. Its coefficient at
$t^Nu^k$ is $\binom{N-k}k/(N-k)$. Taking $u=-1$ proves
\eqref{first}, hence $T_1(N)=T_1(N/p)$ for $p>3$ since
$p\equiv\pm1\bmod6$.

For \eqref{second} put $L(t)=\log((1-t)/(1-t-t^2))$. Its
coefficient at $t^N$ is $(V_N-1)/N$. The generating series for
$T_2(N)/N$ is the sum of those with weights $1/(N-k)$ and $1/k$
against $\binom{N-k}k$, for $k>0$, by partial fractions.
The former is $L(t)$ by the preceding argument. The latter is
\[
 \sum_{k\ge1}\frac{t^{2k}}{k(1-t)^{k+1}}=\frac{L(t)}{1-t}.
\]
Taking coefficients proves \eqref{second}.

\section{The two unit series}\label{dil}
Here and through Section~\ref{comparison}, $p>5$.
We use the Coleman dilogarithm $\Li$ with the power series
$\sum_{j\ge1}x^j/j^2$ at zero and the logarithm with $\log p=0$.
We use the existence and differentiation law
$d\Li(x)=-\log(1-x)\,dx/x$ of \cite[\S\S5--6]{coleman}
and the uniqueness and constant principles
\cite[Corollaries 4.13--4.14]{besser}. The functions below are
taken on the line with the relevant singular residue classes removed.
Whenever a pullback is made, the common domain is the tube of an
open subcurve of the projective line, hence geometrically connected.

\begin{lemma}\label{golden}
At either root $x$ of $x^2=x+1$ one has
\[
 \Li(x)=\tfrac12\log^2 x.
\]
\end{lemma}
\begin{proof}
Write $L=\Li$. Differentiation makes each of
$L(z)+L(1-z)+\log z\log(1-z)$ and
$L(z)+L(1/z)+\frac12\log^2 z$ constant. Duplication
$L(z^2)=2L(z)+2L(-z)$ holds by its series at zero and continuation.
If $I$ is the second constant, evaluation at $-1$ gives
$I=2L(-1)$. At a square root $i$ of $-1$, duplication gives
$L(-1)=2(L(i)+L(-i))=2I$, so $I=0$. At a primitive sixth root
$z$, $1-z=1/z$ and both logs vanish. Hence the first constant also
vanishes. These evaluations can be made over an unramified extension.
For the stated $x$, both $x$ and $1-x$ are units, as are $x+1=x^2$
and $1-x^2=-x$. Since $1-x=-1/x$, reflection and inversion give
$L(-x)=L(x)-3\log^2 x/2$. Inserting this in duplication and
$L(x^2)+L(-x)=-2\log^2 x$ gives $5L(x)=5\log^2 x/2$.
\end{proof}

\begin{lemma}\label{units}
On $|x|_p\le1$, $|1-x|_p=1$ define
\[
 f(x)=-\log(1-x)+p^{-1}\log(1-x^p),\qquad
 g(x)=\Li(x)-p^{-2}\Li(x^p).
\]
Then both functions are integral and for $r=v_p(N)\ge1$,
\begin{equation}\label{unit}
 \sum_{\substack{1\le j<N\\p\nmid j}}\frac{x^j}{j}
 \equiv(1-x^N)f(x)+Nx^Ng(x)\pmod{p^{2r}}.
\end{equation}
\end{lemma}
\begin{proof}
On the open disc at zero these are the unit-index series with
coefficients $j^{-i}$, $i=1,2$. An overconvergent representative
is obtained from $j=a+pk$ by expanding in $pk/a$,
\[
 \sum_{a=1}^{p-1}\frac{x^a}{a^i}
 \sum_{m\ge0}\binom{-i}m(p/a)^m
 \left[(Y\,d/dY)^m(1-Y)^{-1}\right]_{Y=x^p}.
\]
Inductively the rational derivative has denominator $(1-Y)^{m+1}$
and integral numerator of degree at most $m$. The series is therefore
integral there and converges even if the two bounds on $|x|_p$ and
$|1-x^p|_p^{-1}$ are enlarged slightly above one. Coleman
uniqueness identifies it with the indicated function.
Modulo $p^t$, $t\ge1$, its representative is
\[
 \frac{\sum_{1\le j<p^t,\ p\nmid j}x^j/j^i}{1-x^{p^t}}.
\]
Indeed, in the series at zero the coefficients are periodic at
that precision. The denominators are units, and this formal
test suffices also on the closed domain. To see this, truncate the
overconvergent expression at $m=t-1$, then clear all denominators
with constant coefficient one. The resulting polynomial congruence
is coefficientwise. Now subtract the tail starting at $N$, using
$(N+j)^{-1}\equiv j^{-1}-Nj^{-2}\bmod p^{2r}$ for $p\nmid j$.
The same polynomial test gives \eqref{unit}.
\end{proof}
\section{The cubic comparison}\label{comparison}
\begin{proposition}\label{base}
For $e=1$ and $p>3$, or $e=2$ and $p>5$, we have
\[
 T_e(N)-T_e(N/p)\in p^{(e+1)r}\Zp,\qquad r=v_p(N)\ge1.
\]
\end{proposition}
\begin{proof}
The first case was proved in \eqref{first}. In the second case
set $M=N/p$. For each $x\in\{\alpha,\beta\}$ take $X=\sigma(x)$,
where $\sigma$ is arithmetic Frobenius of the unramified splitting
field, and put $\lambda=\log(x^p/X)$. The discriminant is $5$, so
both roots are units in that field and $\lambda\in p\oo$ in its
ring of integers $\oo$. We compare \eqref{second} at $N$ with
$p^{-1}$ times that identity at $M$, using $X$ at $M$.

The constant $-1$ cancels on multiples of $p$ and at the endpoint.
On unit indices its contribution is zero modulo $p^{2r}$. In fact
pairing $j$ with $N-j$ reduces the harmonic sum to
$-N/2$ times the reciprocal-square sum at this precision. The latter
vanishes modulo $p^r$ by partition into complete unit systems
modulo $p^r$ and the permutation induced by multiplication by two.
The contribution at unit indices from $x$ is \eqref{unit}.

For $y=X\exp(t)$ the remaining difference from $x$ is exactly
\begin{equation}\label{integral}
 \frac1p\int_0^\lambda
 \left\{\frac{y}{1-y}+y^M\left(2-\frac1{1-y}\right)\right\}dt .
\end{equation}
The integral of $\sum_{j=1}^{M-1} y^j+2y^M$ compares the two
endpoints $X$ and $x^p$. All integrals here are differences of
analytic primitives on a single disc. Put $t=\lambda u$ and replace
$y^M=x^N\exp(M\lambda(u-1))$ by
$x^N(1+M\lambda(u-1))$ inside \eqref{integral}.
The error after division by $p$ belongs to $p^{2r}\oo$.
Indeed, the coefficient of $u^i$ in $(1-X\exp(\lambda u))^{-1}$
has valuation at least $i-v_p(i!)$, by repeated application of
$Y\,d/dY$ at $X$ and $1-X$ a unit. The integral of
$u^i(u-1)^j$ from 0 to 1 equals $(-1)^ji!j!/(i+j+1)!$
by polynomial integration. Thus each term with $j\ge2$ has
valuation at least
\[
 rj+i-v_p((i+j+1)!)\ge 2r.
\]
For $m=i+j\ge2$, $v_p((m+1)!)\le m-2$ by the factorial
valuation formula, checking $m=2$ separately. The valuations tend
to infinity with $m$, as is also seen from
$v_p((m+1)!)\le m/(p-1)$. This justifies the integration of the
expanded series, including the case $\lambda=0$.

Combining \eqref{unit} and \eqref{integral}, the part independent
of $x^N$ is $-\log(1-x)+p^{-1}\log(1-X)$, which sums to zero
since $(1-\alpha)(1-\beta)=-1$. The coefficient of $x^N$ from the
constant term of the exponential together with $-f(x)$ becomes
\[
 -f(x)+p^{-1}\big(\lambda+\log(1-x^p)-\log(1-X)\big)
 =\log(x(1-x))-p^{-1}\log(X(1-X))=0 .
\]
For the coefficient of $Nx^N$ note that
$2-(1-y)^{-1}=1+(d/dt)\log(1-y)$. Integrating the term
$t-\lambda$ by parts gives the coefficient
\[
 g(x)+p^{-2}\left(-\lambda^2/2+\lambda\log(1-X)
               +\Li(x^p)-\Li(X)\right).
\]
This equals $D(x)-p^{-2}D(X)$ with
$D(z)=\Li(z)-\log^2 z/2$, since $\log(1-X)=-\log X$ and
$\lambda=p\log x-\log X$. Lemma~\ref{golden} makes both terms
zero. We have proved the comparison of the normalized expressions
modulo $p^{2r}$. Multiplying by $N$ gives the proposition.
\end{proof}

\section{The dilation difference}\label{dif}
For the arithmetic proof we include the form of Jacobsthal's
congruence needed at the endpoint $p=5$ as well.
\begin{lemma}\label{jac}
For $p\ge5$, $0<v<u$ and $p\mid u,v$,
\[
 \binom uv\Big/\binom{u/p}{v/p}\in
 1+p^{v_p(uv(u-v))}\Zp .
\]
At $v=0,u$ the quotient is one.
\end{lemma}
\begin{proof}
Deleting multiples of $p$ from the product leaves
$\prod_{0<i<v,\ p\nmid i}(1-u/i)$, because $v-v/p$ is even.
Pair $i$ with $v-i$. There is no unit fixed point. Each pair
has product $1+u(u-v)/(i(v-i))$. Set $s=v_p(v)$ and
$t=v_p(u(u-v))\ge2$. For $m\ge1$ the sum of
$(i(v-i))^{-m}$ over pairs is congruent modulo $p^s$ to
$(-1)^m/2$ times the sum of $i^{-2m}$ over all the unit indices.
This latter sum belongs to $p^{s-1}\Zp$ by lifting complete
residue systems one level at a time. Indeed the sum over all
lifts at level $h$ is $p$ times the sum at level $h-1$
modulo $p^{h-1}$. For $m=1$ multiplication by two gives the
stronger bound $p^s$. Thus the logarithm of the product has
linear term of order at least $t+s$ and terms of order at least
$mt+s-1-v_p(m)\ge t+s$ for $m\ge2$. Exponentiation proves the claim.
\end{proof}

Use $F_j=\prod_{0<i<j}(1-N/i)$ and
$K_k=\prod_{k<i<2k}(1-N/i)$. Then $V=F_k$, $W=F_{2k}$ and
\[
 B(k)K_k=2(-1)^{k-1}\binom{N-k-1}{k-1},\qquad
 J_e(N,k)=-\frac{N^e}{2k^e}(-1)^{(e-1)k} B(k)K_k .
\]
Both follow by expanding the factorials. By Lemma~\ref{jac}
applied to $2k,k$ when $s=v_p(k)>0$, and directly otherwise,
\begin{equation}\label{mu}
 \mu_e(k)\in B(k)p^{(3-e)s}\Zp.
\end{equation}

\begin{lemma}\label{difference}
For a monomial $P=U^hV^jW^l$ allowed in Theorem~\ref{A},
\begin{equation}\label{delta}
 -\frac{2(D_e(N;P)-D_e(N/p;P))}{N^e}
 \equiv \sum_{\substack{1\le 2k\le N\\p^r\nmid k}}
   \mu_e(k)K_kU^h F_k^j F_{2k}^l\pmod{p^r}.
\end{equation}
\end{lemma}
\begin{proof}
Pair each multiple $k$ of $p$ with $k/p$ at length $N/p$.
The signs agree and $U,N/k$ are unchanged. Suppose first that
$s=v_p(k)\ge r$. In $J_e$, the factor $d(N,k)$ is integral,
being $\binom{N-k}k+\binom{N-k-1}{k-1}$. Its ratio to the
corresponding smaller value is the Jacobsthal quotient of
$\binom{N-k}k$, congruent to one modulo $p^{2r+s}$.
The same precision holds for the two $F$ ratios by writing
$F_i=(-1)^{i-1}(i/N)\binom Ni$, $i=k,2k$. Endpoints use
the exact quotient one. The product itself has valuation at least
$(s-r)(j+l-h-e+1)$ since $v_p(F_i)\ge s-r$ and
$v_p(U)\ge r-s$. Thus the difference of the two summands has
valuation at least
\[
 3r+(s-r)(j+l+2-e-h)\ge 3r .
\]
After removing $N^e$ this suffices.

For $0<s<r$, both $F$ ratios are one modulo $p^{r+2s}$,
by the same formula. The $K$ ratio is their quotient since
$F_{2k}=F_k U K_k$. Consequently the full weight $K_kP$
changes by a relative multiple of $p^{r+2s}$. The product
$B(k)K_kP$ is integral by the displayed binomial identity and
$U\in\Zp$. Replacing the lower weight by the upper one costs
at least $r+2s-es\ge r$ digits after normalization, because
$B(k/p)/B(k)$ is a unit. The normalized difference remaining
is the term in \eqref{delta}. At $s=0$ only the upper summand
occurs, giving exactly that term.
\end{proof}

\section{Shifts and removal of the weights}
Fix $L=p^r$, $A=aL$ with $a\ge0$, $d\in I_c(L)$,
$k=A+d$, and $s=v_p(d)<r$. We use temporary notation
\[
 R_A(d)=
 \frac{\prod_{1\le i\le2d,\ L\nmid i}(1+2A/i)}
      {\prod_{1\le i\le d}(1+A/i)^2}.
\]
All factors are units. Since exactly $c$ multiples of $L$ occur
in the numerator range, expansion of the factorials gives
$B(k)=B(A)B(d)(1+2a)^cR_A(d)$, with $B(0)=1$.

\begin{lemma}\label{shift}
For every such shift one has
\[
 \frac{\mu_e(A+d)}{(-1)^{(e-1)A} B(A)(1+2a)^c}
 \equiv R_A(d)\mu_e(d)\pmod{p^r}.
\]
\end{lemma}
\begin{proof}
If $s>0$, the lower factorization uses length $L/p$ and
the same $a,c$. The ratio $B(A/p)/B(A)$ is one modulo
$p^{3r}$, also for $A=0$. The ratio of $R_A(d)$ to the lower
product is one modulo $p^{r+2s}$. Indeed the omissions of the
multiple $L$ cancel, and the ratios are Jacobsthal quotients
for $\binom{2A+2d}{2d}$ and $\binom{A+d}d^2$. These errors
lose at most $es$ digits upon division by $k^e$. For $s=0$
there is no lower term. In either case the combined expression
has the asserted form with $k^e$ still in the denominator in
place of $d^e$. Their ratio differs from one by a multiple of
$p^{r-s}$ and \eqref{mu} supplies at least $s$ further digits.
\end{proof}

\begin{lemma}\label{strip}
Assume Theorem~\ref{B} for all positive exponents less than $r$.
Each shifted sum of that theorem at exponent $r$ is congruent
modulo $p^r$ to an integral multiple of
\[
 E_c=\sum_{d\in I_c(L)}\mu_e(d).
\]
The same is true of the portion of \eqref{delta} with $k=A+d$,
provided $2a+c<q=N/L$. For $a=0$, $P=1$, its multiple is one
if $c=0$ and $1-q$ if $c=1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{shift} the constant for the shifted sum is
$(-1)^{(e-1)A} B(A)(1+2a)^c$. For the weighted sum we must
first combine this factor with all factors having indices
divisible by $L$. The part from $K_k$ is
\[
 \prod_{i=a+1}^{2a+c}(1-q/i)
 =(-1)^{a+c}\binom{q-a-1}{a+c}\Big/\binom{2a+c}{a+c}.
\]
It is harmless even when this quotient is nonintegral. Indeed
$B(A)/B(a)$ is a unit by repeated Jacobsthal, and
$B(a)(1+2a)^c/\binom{2a+c}{a+c}$ is $1$ or $a+1$
according as $c=0$ or $1$. The high factors from $F_k,F_{2k}$
are $(-1)^a\binom{q-1}a$ and
$(-1)^{2a+c}\binom{q-1}{2a+c}$, respectively. This explains
the use of the divided form in Lemma~\ref{shift} and gives the
stated multiples at $a=0$, $P=1$. We can discard $U^h$ after
this operation since it differs from one by a multiple of
$p^{r-s}$ and \eqref{mu} supplies the missing digits.

It remains to discard $R_A(d)$ and the factors of $K_k,F_k,F_{2k}$
with indices of valuation below $r$. Insert these factors into
the sum defining $E_c$ in decreasing order of the valuation
$t$ of their indices, treating all factors of a fixed valuation
together. At step $t$ the change in the weight belongs to
$p^{r-t}\Zp$. For $t>0$, on offsets not divisible by $p^t$,
it depends only on $\lfloor d/p^t\rfloor,\lfloor2d/p^t\rfloor$.
Indeed all retained indices are multiples of $p^t$ and $A$
is fixed. Thus it is constant on each translated half of the
shorter blocks of size $p^t$. Because $L/p^t$ is odd these
halves and isolated multiples of $p^t$ partition $I_c(L)$.
On the halves the sum of $\mu_e$ lies in $p^t\Zp$ by induction.
At isolated multiples this holds pointwise by \eqref{mu}.
At $t=0$ the change is already zero modulo $p^r$ termwise.
This proves both assertions, with no induction needed for $r=1$.
\end{proof}

\section{Closing the induction}\label{finish}
Assume Theorem~\ref{B} below height $r$. Apply
Lemma~\ref{difference} with $P=1$ at $N=L$.
Proposition~\ref{base} makes the left side zero modulo $p^r$.
There is just the first half of the unshifted block, so
Lemma~\ref{strip} gives $E_0\equiv0\bmod p^r$.
At $N=2L$, the index $L$ is omitted, leaving both halves.
Their contributions are $E_0$ and $-E_1$. Thus both base sums
vanish. The first assertion of Lemma~\ref{strip} now proves
Theorem~\ref{B} at height $r$ for every shift.

For any $q=N/L$ prime to $p$, the positive indices in
\eqref{delta} are exactly the disjoint groups $aL+I_c(L)$
with $2a+c<q$. Each group vanishes modulo $p^r$ by
Lemma~\ref{strip}. Restoring $N^e$ and taking linear combinations
over $\Zp$ proves Theorem~\ref{A}.

\section{Specializations and boundary examples}\label{examples}
From $\binom Nk=(-1)^{k-1}(N/k)V$ and
$\binom N{2k}=-(N/(2k))W$ we get
\[
 a_N-1=D_1(N;UW/2),\qquad b_N-1=D_2(N;-UV^2),
 \qquad c_N-1=D_2(N;-UW^2/4).
\]
These choices satisfy the degree condition, proving
Corollary~\ref{C}. The mixed weight $-UVW/2$, for instance,
also gives the cubic precision and leads to the sum with terms
$(-1)^k\binom Nk\binom N{2k}\binom{N-k}k$.
The prime restrictions cannot simply be dropped. We have
$a_3-a_1=-6$, $b_5-b_1=400$, and $c_5-c_1=475$.
The support bound on $P$ is sufficient. Whether additional
monomials work because of cancellations between high indices
is a separate question.

\section{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R2/code}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

The CPU script \texttt{check\_sun82.py} evaluates all five original
and comparison sums by exact integer and rational arithmetic. It
checks heights through three at 5 and 7, two at 11 and 13 and one
at 17 and 19, subject to the stated restrictions, with three shifts
for the two central half sums. The companion script
\texttt{check\_weighted\_83.py} makes 1,260 comparisons at
$p=5,7,11,13$, testing every admissible $h$ for seven pairs
$(j,l)$, including mixed powers. Both scripts use Python 3.10
or later, with assertions enabled, and have no external dependencies.
These finite checks are independent of the induction.

\section{Provenance statement}
ChatGPT and Codex assisted in the derivations, prior-work search,
writing and exact checks. The manuscript awaits human review. The
Lean verifications cited below concern the earlier special cases.
No formal verification of the general theorems is claimed.

\end{document}